\documentclass[11pt,reqno]{amsart}
\usepackage{amssymb,booktabs,microtype}
\usepackage[letterpaper,textwidth=5.98in,textheight=8.65in,centering]{geometry}
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\hypersetup{
  pdftitle={Subrank of iterated multiplication in associative algebras},
  pdfauthor={Kevin Cui},
  pdfsubject={Algebraic complexity and tensor restrictions},
  pdfkeywords={subrank, matrix multiplication, cycle tensors, radical, direct sums}
}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\im}{im}

\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Span}{span}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathrm Q}
\newcommand{\bQ}{\underline{\mathrm Q}}
\newcommand{\dd}{\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\orcidlink}{\href{https://orcid.org/0009-0000-7935-6525}{0009-0000-7935-6525}}
\newcommand{\doiref}[1]{\href{https://doi.org/#1}{\textup{doi:}\nolinkurl{#1}}}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{\textup{arXiv:}\nolinkurl{#1}}}
\title[Subrank of iterated multiplication]{Subrank of iterated multiplication in~associative~algebras}
\author[Kevin Cui]{Kevin Cui}
\date{December 28, 2026}
\thanks{Kevin Cui, ORCID \orcidlink. See the disclosure on AI use at the end.}
\begin{document}

\begin{abstract}
How many independent products of scalars can be recovered by
linear maps from a single product of $k$ elements of an algebra?
For every finite-dimensional unital associative algebra over any
field, we prove that this number eventually equals the sum of the
matrix sizes in the Artin--Wedderburn decomposition of the
semisimple quotient. Over the complex numbers the border subrank
has the same stable value. When the quotient is a product of
copies of the ground field, we determine the extremal profile
for each radical nilpotency index.
For $k\ge2$ square matrix inputs of size $d$, the subrank is at most
$d+d(d-1)/k$, with equality precisely at $d=1$ and $d=k+1$.
A comparison of two flags of matrix ranges gives the bound for
rectangular products and joint restrictions of direct sums.
Known degenerations then yield a quadratic gap between exact and
border subrank at every fixed order at least three. A separate
permutation argument shows that periodic matrix product states
of width $d$ admit no nonzero equation of degree at most $d+1$
at orders below $(d+1)!$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

How many coordinatewise products can one recover from a single
product of $k$ elements of an algebra? Each input is encoded by
a linear map, the elements are multiplied in order, and a linear
map reads out the answer. The maps for different inputs may be
chosen independently. For a full matrix algebra the question is
equivalent to asking which diagonal tensors admit a periodic
matrix product representation of a given width.

Let $K$ be a field. The \emph{subrank} $\Q(T)$ of an $n$-linear form
is the largest $r$ for which linear substitutions in its $n$ arguments
give the diagonal
\[
      \Delta_{n,r}(x^{(1)},\ldots,x^{(n)})
           =\sum_{i=1}^r x_i^{(1)}\cdots x_i^{(n)} .
\]
We also use the term \emph{exact subrank} to distinguish this
operation from taking limits. For a nonzero finite-dimensional
unital associative $K$-algebra $A$, write $P_k(A)$ for the tensor
of $k$-fold multiplication, paired with the output dual to give
a form of order $k+1$. Put $q_k(A)=\Q(P_k(A))$.
The sequence $q_k(A)$ is nonincreasing. In a restriction of size $r$,
set the first encoded vector to $(1,\ldots,1)\in K^r$. The resulting
fixed algebra element is absorbed into the adjacent input by linear
multiplication.
The first question is what survives as $k$ tends to infinity.

\subsection{The stable value}
Let $R$ be the Jacobson radical of $A$. If
\[
          A/R\simeq\prod_{\alpha=1}^m\Mat_{d_\alpha}(D_\alpha)
\]
with division algebras $D_\alpha$, put $s=\sum_\alpha d_\alpha$.
Scalar diagonal matrices in the quotient give $q_k(A)\ge s$
for every $k$. Our first result is that this elementary construction
is eventually optimal, over the original field.

\begin{theorem}\label{thm:intro-algebra}
For every finite-dimensional unital associative algebra as above,
\[
                       \lim_{k\to\infty} q_k(A)=s .
\]
More precisely, if $R^l=0$ and $N=\dim_K(A/R)$, then $q_k(A)=s$ for
\[
                  k\ge (N-s+1)\big((l-1)(s+1)+1\big).
\]
For semisimple $A$ one has $q_k(A)\le s+(\dim_K A-s)/k$.
\end{theorem}

The number $s$ counts matrix rows over the division algebras.
For example, a field extension of finite degree contributes one,
regardless of that degree. In the case $A/R=K^s$ we determine
the largest possible $q_k(A)$ for each $k$ and each radical
nilpotency index $l$. For $k\ge l$ it is
$\lfloor ks/(k-l+1)\rfloor$.
The proof uses a comparison on disjoint intervals of inputs
and a construction by paths in a finite directed graph.

Over $\C$ one can also ask for the largest diagonal obtainable
as a coefficientwise limit of restrictions. This is the
\emph{border subrank}, denoted by $\bQ$. The next result shows
that the distinction between the two notions disappears at
large order for every fixed algebra.

\begin{theorem}\label{thm:intro-border}
For a finite-dimensional complex unital associative algebra,
\[
                 \lim_{k\to\infty}\bQ(P_k(A))=s .
\]
When $A/R=\C^s$, the maximum over algebras of a prescribed
radical nilpotency index $l$ is the same for exact and border
subrank at every order.
\end{theorem}

Theorem~\ref{thm:borderstable} gives an explicit threshold.
It uses polynomial identities obtained by permuting inputs in
parallel copies of the product. The degree of these identities
has a limitation of its own. For periodic matrix product states
of width $d$, there is no nonzero equation of degree at most $d+1$
at any order below $(d+1)!$ (Theorem~\ref{thm:degree}).

\subsection{Cycles and joint restrictions}
For square matrices let
\[
       C_n(d)(A_1,\ldots,A_n)=\tr(A_n\cdots A_1).
\]
The nondegenerate trace pairing identifies this form with
$P_{n-1}(\Mat_d(K))$. In a direct sum of such tensors each argument
belongs to a direct sum of matrix spaces, and the form is the sum of
the traces. A restriction can mix different summands at every site.
All summands use the same cyclic order.

\begin{theorem}\label{thm:intro-cycle}
For $n\ge3$ and positive integers $d_1,\ldots,d_J$,
\begin{equation}\label{eq:intro-cycle}
  \Q\left(\bigoplus_{\ell=1}^J C_n(d_\ell)\right)
        \le\sum_{\ell=1}^J\frac{d_\ell(d_\ell+n-2)}{n-1}.
\end{equation}
Equality holds if and only if every $d_\ell$ is $1$ or $n$.
In an equality case the labels separate by summand.
At width $n$ the restriction is the cyclic step construction,
up to changes of bond bases, relabelling and nonzero scalings.
\end{theorem}

The construction at $d=n$ keeps matrix entries corresponding to
increments $0,1$ on the cyclic group of order $n$. Closing a path
forces every increment to be the same. The converse is a rigidity
statement about \emph{arbitrary} linear substitutions.
A rectangular version of the upper bound appears in
Theorem~\ref{thm:rect}.

Over $\C$ the known lower bound
$\bQ(C_n(d))\ge d^2/(n-2)$ for $n\ge4$ \cite[Theorem~4.1]{CGZ}
and Theorem~\ref{thm:intro-cycle} separate exact and border subrank
for every fixed order $n\ge4$ and all sufficiently large $d$.
The gap is at least
\[
                  \frac{d^2-(n-2)^2d}{(n-1)(n-2)} .
\]
It scales by at least the same factor under direct copies, even
though subrank need not be additive. For instance,
\[
                 20\le\Q(C_4(8))\le 26<32\le\bQ(C_4(8)).
\]

\subsection{When the number of sites grows}
For $d\ge3$, let $n_*(d)$ be the last order for which the exact
subrank of $C_n(d)$ exceeds $d$. Section~\ref{sec:discrete} and
Section~\ref{sec:coord} give
\[
      \left\lfloor\frac{(d+1)^2}{4}\right\rfloor
      \le n_*(d)<\left\lceil\frac{d^2+1}{2}\right\rceil .
\]
Thus the stabilization threshold has quadratic order.
For restrictions that only select, rescale and relabel matrix
entries, the lower endpoint is exact. In fact we determine their
optimum for all $n\ge d$. A different construction keeps $d+1$
terms by a degeneration through order $\binom{d+1}{2}$.
Consequently the strict gap also occurs in a range where the
exact subrank has already stabilized.

\subsection{Prior work}
Strassen introduced subrank in the study of bilinear complexity
\cite{Str}. For ordinary square matrix multiplication the border
subrank is $\lceil 3d^2/4\rceil$, by Strassen's degeneration and the
geometric rank upper bound of Kopparty, Moshkovitz and Zuiddam
\cite{Str,KMZ}. For exact subrank, Vengrovski
\cite[Theorems~1 and~2]{Ven} obtained the upper bound $d(d+1)/2$,
its rectangular counterpart and the equality cases. Our results at
$n=3$ recover those bounds by a different dimension argument.
The passage from rank-one coefficients to matrix units in
Section~\ref{sec:rigidity} extends the argument of
\cite[Sections~4--5]{Ven}.

Christandl, Lucia, Vrana and Werner \cite[Section~5.2]{CLVW} gave the
four-cycle degeneration of size $\lceil d^2/2\rceil$.
Chang, Gesmundo and Zuiddam \cite{CGZ} studied higher-order border
subrank, including iterated matrix multiplication and the stable
behavior of local commutative algebras. We use their border lower
bounds and address exact restriction for arbitrary associative
algebras. On the rank side, Bl\"aser, Mayer and Shringi
\cite[Theorem~19]{BMS} extended the Alder--Strassen lower bound to
iterated multiplication. Their parameter counts the simple factors
of the semisimple quotient. The stable subrank here sums their matrix
sizes.

\subsection{Method}
A prefix of a matrix product spans a space $W_t$. Products whose
coordinate labels do not all agree span a subspace $U_t$.
Each quotient $W_t/U_t$ has dimension $r$, and multiplication by a
single coefficient acts as a rank-one coordinate projection between
successive quotients. The difficulty is that this multiplication can
be very singular on the ambient matrix spaces.

Section~\ref{sec:chain} uses two flags on the range spaces, one
for $W_t$ and one for $U_t$. They are obtained by maximizing
dimension minus a weighted dimension penalty, as in the
Harder--Narasimhan formalism for modular lattices \cite{Cornut}
and submodular methods for quiver representations \cite{IOS}.
We use a shift of the penalty by one at each step. It exactly
compensates for one possible dimension outside the next kernel.
Integrating the difference of the two flag profiles gives the
matrix-chain bound. Section~\ref{sec:cycle} applies it to cycles.
Section~\ref{sec:algebra} then handles the radical by tracking the
last radical power at which each label can still be detected.
Section~\ref{sec:permutations} treats limits by a polynomial test,
which avoids choosing limiting prefix spaces.

\section{A dimension estimate for a sequence of matrix spaces}\label{sec:chain}

We work over an arbitrary field $K$. Fix an integer $n\ge3$.
For $0\le t<n$ and $1\le\ell\le J$, let $V_{t\ell}$ be a vector
space of positive dimension $d_{t\ell}$.
Put
\[
 \mathcal B_t=\bigoplus_{\ell=1}^J\Hom(V_{0\ell},V_{t\ell}),
 \qquad
 L_\ell=\frac{d_{0\ell}+n-2}{n-1},\qquad
 S_t=\sum_\ell L_\ell d_{t\ell}.
\]
For each $1\le t<n$ suppose that $U_t\subset W_t\subseteq\mathcal B_t$
are subspaces with $\dim W_t-\dim U_t=r>0$.
For $1\le t<n-1$ assume that there is a family of blockwise maps
$A=(A_\ell:V_{t\ell}\to V_{t+1,\ell})$ with the following properties.
\begin{enumerate}
\item Left composition by each $A$ sends $W_t$ into $W_{t+1}$ and
$U_t$ into $U_{t+1}$.
\item Each induced map $W_t/U_t\to W_{t+1}/U_{t+1}$ has rank at most
one. Their linear span contains an isomorphism.
\end{enumerate}
The maps need not be injective on the ambient spaces.

\begin{theorem}\label{thm:chain}
Under these hypotheses,
\begin{equation}\label{eq:chain-bound}
                       r\sum_{t=1}^{n-1}\frac1{S_t}\le n-1.
\end{equation}
\end{theorem}

Our use of rank one is local. At every step the images of an entire
subspace, under any one transition, can contribute at most one
dimension outside the next kernel. We convert this loss of one
dimension into a shift of a real parameter.

\subsection{Flags from dimension functions}
A subspace $H$ of the blockwise range will mean a tuple
$(H_\ell\subseteq V_{t\ell})_\ell$, ordered by componentwise
inclusion. For $X\subseteq\mathcal B_t$ write
\[
 X[H]=X\cap\bigoplus_\ell\Hom(V_{0\ell},H_\ell),
 \qquad f_X(H)=\dim X[H],\qquad
 \omega(H)=\sum_\ell L_\ell\dim H_\ell .
\]
Let $|H|=\sum_\ell\dim H_\ell$. For $p\in\mathbb R$ write
$H_X(p)$ for the greatest maximizer of
\begin{equation}\label{eq:surplus}
                    f_X(H)+(t-1)|H|-p\omega(H).
\end{equation}
The shift $t-1$ in this expression changes by one at every transition.

\begin{lemma}\label{lem:filtration}
The greatest maximizer exists. The spaces $H_X(p)$ form a decreasing
flag, with only finitely many changes. They equal the full range
for $p<0$ and zero for $p>n-1$. If $Y\subseteq X$, then
$H_Y(p)\subseteq H_X(p)$ for every $p$.
\end{lemma}
\begin{proof}
The values in \eqref{eq:surplus} form a finite set at fixed $p$.
For $Y\subseteq X$ and any $H,G$ the inclusion of matrix spaces gives
\begin{equation}\label{eq:lattice}
 f_X(H+G)-f_X(H)\ \ge\ f_Y(G)-f_Y(H\cap G).
\end{equation}
Indeed, $Y[G]\cap X[H]=Y[H\cap G]$. For $X=Y$ this is
supermodularity. Adding the two modular terms in \eqref{eq:surplus}
preserves it. Sums of maximizers are therefore maximizers, which
gives a greatest one. If $p\le q$, take $H=H_X(p)$ and $G=H_Y(q)$.
The gain at $p$ on enlarging $H$ to $H+G$ is at least the gain
at $q$ on enlarging $H\cap G$ to $G$. The latter is nonnegative,
so $G\subseteq H$ by maximality. The endpoint assertions follow
from $0\le f_X(H)\le\sum_\ell d_{0\ell}\dim H_\ell$ and
$(n-1)L_\ell=d_{0\ell}+n-2$. A proper inclusion changes
the integer $|H|$.
\end{proof}

Define the area of a subspace relative to this flag by
\[
                 a_X(H)=\int_0^{n-1}\omega(H\cap H_X(p))\,\dd p .
\]
All integrals in the proof are integrals of step functions.

\begin{lemma}\label{lem:area}
For every $H$,
\begin{equation}\label{eq:area}
                    f_X(H)+(t-1)|H|\le a_X(H).
\end{equation}
Equality holds at each member of the flag, in particular at the
full range.
\end{lemma}
\begin{proof}
Write the flag in increasing order as
$0=E_0\subsetneq E_1\subsetneq\cdots\subsetneq E_m$,
and let $p_i$ be the parameter at which $E_i$ drops to $E_{i-1}$
as the parameter increases. At $p_i$ both are maximizers, by
continuity of their affine objectives. The loss in
$f_X+(t-1)|\cdot|$ at the jump is $p_i(\omega(E_i)-\omega(E_{i-1}))$.
For arbitrary $H$, the increment in $f_X+(t-1)|\cdot|$ from
$H\cap E_{i-1}$ to $H\cap E_i$ is at most
\[
             p_i\big(\omega(H\cap E_i)-\omega(H\cap E_{i-1})\big).
\]
To see this, apply \eqref{eq:lattice} to $E_{i-1}$ and $H\cap E_i$,
then use optimality of $E_{i-1}$ at $p_i$. Summing gives
\eqref{eq:area}. For $H$ a flag member, each nonzero increment is a
whole jump, giving equality.
\end{proof}

\subsection{One step in the chain}
Abbreviate $H_t(p)=H_{W_t}(p)$, $G_t(p)=H_{U_t}(p)$ and
\[
        m_t(H)=f_{W_t}(H)-f_{U_t}(H).
\]
Thus $m_t(H)$ is the dimension of the image of $W_t[H]$ in
$W_t/U_t$. It is monotone in $H$ and lies between $0$ and $r$.

\begin{lemma}\label{lem:transfer}
At every transition and for every $p$ one has
\[
       A H_t(p)\subseteq G_{t+1}(p)
       \quad\text{for every transition map }A,\qquad
       m_t(H_t(p))\le m_{t+1}(G_{t+1}(p)).
\]
\end{lemma}
\begin{proof}
Write $H=H_t(p)$, $G=G_{t+1}(p)$, $H'=H\cap A^{-1}G$ and
$G'=G+AH$. For each block set
$q_\ell=\dim H_\ell-\dim H'_\ell=\dim G'_\ell-\dim G_\ell$.
Suppose $\sum q_\ell\ge1$. The image of $W_t[H]$ under left
composition by $A$, modulo maps into $G$, has dimension
\[
 f_{W_t}(H)-f_{W_t}(H')
          \ \ge\ \sum_\ell (pL_\ell-t+1)q_\ell
\]
by \eqref{eq:surplus}. At most one dimension is lost by requiring
membership in $U_{t+1}$ first. Consequently
\[
 f_{U_{t+1}}(G')-f_{U_{t+1}}(G)
       \ge\sum_\ell(pL_\ell-t+1)q_\ell-1
       \ge\sum_\ell(pL_\ell-t)q_\ell .
\]
This contradicts the choice of $G$ as greatest maximizer at step
$t+1$. The inclusion holds for all transition maps and so also for
their linear combinations. Apply a combination inducing an
isomorphism of the quotients to obtain the dimension inequality.
\end{proof}

\subsection{Summing the gaps}
\begin{lemma}\label{lem:gap}
At each $t$,
\begin{equation}\label{eq:gap}
    \int_0^{n-1}\big(m_t(H_t(p))-m_t(G_t(p))\big)\,\dd p
                          \ \ge\ \frac{r^2}{S_t}.
\end{equation}
\end{lemma}
\begin{proof}
In each range block choose a basis adapted to both flags. Such a
basis is obtained by choosing, in increasing order, complements in
the intersections of the two flags to the sum of the preceding
intersections. Index the resulting basis vectors by $v$.
Write $L_v=L_\ell$ in block $\ell$. Let $h_v,g_v$ be the lengths
of the parameter intervals on which $v$ belongs to $H_t(p),G_t(p)$
respectively, within $[0,n-1]$. Lemma~\ref{lem:filtration} gives
$0\le g_v\le h_v\le n-1$.

Set $b_v=L_v(h_v-g_v)$. Taking the difference of the two full-range
equalities in Lemma~\ref{lem:area} gives $\sum_v b_v=r$. Applying
the same lemma at a member of each flag gives
\[
       m_t(H_t(p))\ge\sum_{v\in H_t(p)}b_v,\qquad
       m_t(G_t(p))\le\sum_{v\in G_t(p)}b_v .
\]
Here the sums are over the chosen basis. In the first inequality
the $W_t$ term is exact and the $U_t$ term is bounded above.
For the second the roles are reversed. Integrating the difference
and applying Cauchy--Schwarz gives
\[
       \sum_v b_v(h_v-g_v)=\sum_v\frac{b_v^2}{L_v}
         \ \ge\ \frac{(\sum_v b_v)^2}{\sum_v L_v}
         =\frac{r^2}{S_t}.
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:chain}]
For each fixed $p$, Lemmas~\ref{lem:filtration} and~\ref{lem:transfer}
give the interlacing inequalities
\[
     0\le m_1(G_1(p))\le m_1(H_1(p))\le m_2(G_2(p))\le\cdots
       \le m_{n-1}(H_{n-1}(p))\le r.
\]
The sum of the $n-1$ gaps in \eqref{eq:gap} is therefore at most
$r$ at each parameter. Integrating and dividing by $r$ gives
\eqref{eq:chain-bound}.
\end{proof}

\section{From matrix chains to cycles}\label{sec:cycle}

Write $\boldsymbol d=(d_0,\ldots,d_{n-1})$ and $V_i=K^{d_i}$,
with indices read cyclically. The cycle tensor is the multilinear form
\[
 C(\boldsymbol d)(A_1,\ldots,A_n)=\tr(A_n\cdots A_1),
             \qquad A_i:V_{i-1}\longrightarrow V_i .
\]
For an array of widths $(d_{i\ell})$ we use $\boldsymbol d_\ell$
for its $\ell$th column. All direct sums use the same cyclic order
of arguments.

\begin{theorem}\label{thm:rect}
For arbitrary positive widths and any choice of the initial cut $q$,
\begin{equation}\label{eq:rect}
 \Q\left(\bigoplus_{\ell=1}^J C(\boldsymbol d_\ell)\right)
 \ \le\
 \left(\sum_{t\ne q}
     \frac{1}{\sum_\ell (d_{q\ell}+n-2)d_{t\ell}}\right)^{-1}.
\end{equation}
\end{theorem}

\begin{proof}
Rotate the indexing so that $q=0$. Fix a restriction to a diagonal
of size $r$. For each argument $j$ let $A_{j,i}$ be the tuple of
matrices assigned to the $i$th coordinate vector.
For $1\le t<n$, let $W_t$ be the span of the blockwise products
\[
                     A_{t,i_t}\cdots A_{1,i_1}.
\]
There is a linear surjection $\lambda_t:W_t\to K^r$ assigning
$e_i$ to a constant word $i^t$ and zero to every nonconstant word.
Indeed, pairing a product with the complementary constant word
$j^{n-t}$ by the sum of the traces gives exactly its prescribed
$j$th coordinate. Put $U_t=\ker\lambda_t$.

For $1\le t<n-1$, left multiplication by $A_{t+1,i}$ satisfies
\[
            \lambda_{t+1}(A_{t+1,i}X)=(\lambda_t(X))_i e_i.
\]
The induced coordinate projections have rank one and sum to the
identity. Theorem~\ref{thm:chain} applies, and substitution of $S_t$
gives \eqref{eq:rect}.
\end{proof}

At $n=3$ the right side is a bound for joint extraction of independent
scalar products from rectangular matrix products. For a single
$b\times a$ by $a\times c$ product, choosing the shared dimension
$a$ at the initial cut gives $(a+1)bc/(b+c)$, the bound in
\cite[Theorem~1]{Ven}. With several products this becomes $BC/(B+C)$,
where $B=\sum_\ell(a_\ell+1)b_\ell$ and
$C=\sum_\ell(a_\ell+1)c_\ell$.

\subsection{Equal widths along each cycle}

Write $C_n(d)=C(d,\ldots,d)$ with $n$ arguments. For
$T=\bigoplus_\ell C_n(d_\ell)$ put
$M=\sum_\ell d_\ell$ and $N=\sum_\ell d_\ell^2$.
Theorem~\ref{thm:rect} gives
\begin{equation}\label{eq:equal}
                    M\le\Q(T)\le M+\frac{N-M}{n-1}.
\end{equation}
The lower bound is the restriction to diagonal matrices.
In particular, $\Q(T)=M$ as soon as $n>N-M+1$.
No hypothesis on the ranks of the individual matrices is needed.

\subsection{Equality in the chain argument}\label{sec:rigid-flags}
Assume equality in the upper bound of \eqref{eq:equal}.
All $S_t$ are then equal to $r$. We show that, for each $t$,
each of the two flags of Section~\ref{sec:chain} has one jump, with
\begin{equation}\label{eq:jumps}
                 h_v=t,\qquad g_v=t-1\qquad\text{for all }v.
\end{equation}
Indeed, equality in Cauchy--Schwarz in Lemma~\ref{lem:gap} gives
$b_v=L_v$ for every $v$, hence $h_v-g_v=1$. Equality throughout the
integrated inequalities forces, outside the finitely many jump points,
\begin{equation}\label{eq:dist}
      \sum_{v:h_v(t)\ge p} L_v
          =m_t(H_t(p))=m_{t+1}(G_{t+1}(p))
          =\sum_{v:g_v(t+1)\ge p} L_v
             \quad(1\le t<n-1).
\end{equation}
Here we indicate the time in the notation for the two jump parameters.
Every discarded term in the proof of the chain bound was nonnegative.
Now $U_1=0$ by injectivity of the first substitution, so that
$g_v(1)=0$. Since all $L_v$ are positive, \eqref{eq:dist} propagates
a single jump to a single jump at the next time. This proves
\eqref{eq:jumps}.

At parameter $p=t$ the full range is a maximizer for $W_t$ and
zero is a maximizer for $U_{t+1}$, by continuity at the jumps.
For any $A=A_{t+1,i}$ let $q_\ell$ denote its rank in block $\ell$.
Taking $H=\ker A$ in the first comparison and $H=\im A$ in the
second gives
\[
 \dim A W_t\ \ge\ \sum_\ell(tL_\ell-t+1)q_\ell,\qquad
 \dim U_{t+1}[\im A]\ \le\ \sum_\ell(tL_\ell-t)q_\ell .
\]
The first image has at most one dimension outside the second space.
Thus $\sum_\ell q_\ell\le1$. By cyclic rotation every coefficient
at every position has rank one in a single block and is zero elsewhere.
The diagonal coefficient is nonzero, so for a given label this block
is the same at all positions. Each block attains its own bound in
\eqref{eq:equal}, since the bounds sum to $r$.

It remains to analyze a single block of size $d$. Put
$k=(d+n-2)/(n-1)$, so $r=dk$. By \eqref{eq:jumps}, evaluation at
the full range in Lemma~\ref{lem:area} gives, for every segment of
length $1\le t<n$,
\begin{equation}\label{eq:dense}
 \begin{split}
   \dim W_t&=d\,c_t,\qquad c_t=1+t(k-1),\\
   \dim W_t[H]&\le c_t\dim H,\qquad
   \dim U_t[H]\le(c_t-k)\dim H .
 \end{split}
\end{equation}
The same estimates hold for the transposed products in reverse
order, by transposing and reversing the entire restriction.
For every nonzero covector $\beta$ on the range,
$\dim(\beta W_t)\ge c_t$ by applying \eqref{eq:dense} to $\ker\beta$.
Dually $\dim(W_t z)\ge c_t$ for every nonzero input vector $z$.

\section{Rigidity at equality}\label{sec:rigidity}

We continue the single-block analysis. The passage to coordinate
spaces below uses the idea of \cite[Sections~4--5]{Ven}, with the
complementary product of $n-2$ arguments replacing a single matrix.
We give the details because the lengths of the segments enter the
rigidity argument.

\subsection{Simultaneous coordinate spaces}
Write each coefficient of a substitution as
$A_{j,i}=a_{j,i}\beta_{j,i}$ with $a_{j,i}\in V_j$ a column
and $\beta_{j,i}\in V_{j-1}^*$ a row. In particular
$\beta_{j+1,i}(a_{j,i})\ne0$, since the constant word has trace one.
Denote the span of the matrices at position $j$ by $\mathcal A_j$.

Fix $j$. For each label $i$ let
\[
 K_i=\beta_{j+1,i}\mathcal A_j\subseteq V_{j-1}^*,\qquad
 T_i=(\mathcal A_{j-1}\cdots\mathcal A_{j+2})a_{j+1,i}
                                               \subseteq V_{j-1}.
\]
A product of spaces denotes the span of all products, with the
factors in their cyclic order. By \eqref{eq:dense},
$\dim K_i\ge k$ and $\dim T_i\ge c_{n-2}=d-k+1$.
The pairing between $K_i$ and $T_i$ has rank one, as is seen on
the generating words by fixing the coefficient $A_{j+1,i}$ in the
diagonal identity. It follows that
\begin{equation}\label{eq:complement}
              \dim K_i=k,\quad \dim T_i=d-k+1,\quad
              T_i^\perp\subseteq K_i .
\end{equation}
In particular $k$ is an integer. The case $k=1$ gives $d=1$.
Suppose $k\ge2$.

At every cut $j$ choose a basis of $V_j^*$ among the
$\beta_{j+1,i}$. Such a basis exists since evaluation on any
nonzero input vector has dimension at least $k$. Use the
corresponding dual bases in all $V_j$.
For the basis rows at cut $j$ the map from $\mathcal A_j$ to the
direct sum of their $K_i$ is injective. It is an isomorphism by
$\dim\mathcal A_j=dk$. Thus the rows can be specified independently.
Group the basis rows with equal spaces $K_i$. For any $i$, expanding
$\beta_{j+1,i}$ in this basis shows that $K_i$ is the sum of the
row spaces used in the expansion. Since all have dimension $k$, the
expansion lies in just one group.

The coordinate $x_i$ of $A_j(x)$ is obtained by pairing with the
complementary constant word $i^{n-1}$. It therefore depends only
on the row group of $\beta_{j+1,i}$. Project $A_{j,i}$ onto that
group of rows. The projected matrix still belongs to $\mathcal A_j$.
All input coordinates are unchanged, since every coordinate outside
that group was already zero. Thus $a_{j,i}$ is supported on that
same group. In particular,
\begin{equation}\label{eq:groups}
               \beta_{j+1,i}(a_{j,h})\ne0\quad\Longrightarrow\quad K_h=K_i .
\end{equation}

Row independence at position $j-1$ makes $T_i$ a coordinate space.
Indeed, the image of any fixed input subspace under the span of matrices
with independent rows is spanned by a subset of the output basis
vectors. Since $\dim K_i\ge2$, one can choose $h\ne i$ with
$\beta_{j+1,i}(a_{j,h})\ne0$. Then $\beta_{j,h}$ annihilates
$T_i$ by the diagonal identity, but it does not annihilate $T_h$.
By \eqref{eq:complement} and \eqref{eq:groups}, $T_i^\perp$
and $T_h^\perp$ are distinct coordinate hyperplanes in $K_i=K_h$.
Their sum is $K_i$, so $K_i$ itself is coordinate.
This proves that all $\mathcal A_j$ are spanned by matrix units
in the same system of bases.

\subsection{The layered graph}
Draw one part of $d$ vertices for each $V_j$. An allowed matrix
unit is an arrow from its column vertex to its row vertex in the
next part. Every vertex has $k$ incoming neighbors. It has at least
$k$ outgoing neighbors by \eqref{eq:dense}, hence exactly $k$ by
counting. More generally, at distance $t<n$, every vertex reaches
exactly $c_t$ vertices. Indeed, the corresponding product space
is the coordinate space of reachable pairs, every column has
at least $c_t$ entries and there are $d c_t$ entries in total.
The same count holds in reverse.

Every arrow belongs to exactly one cycle of length $n$.
To see existence, $c_{n-1}=d$ gives a return path.
For uniqueness, fix an allowed arrow and choose a coefficient
$A_{j,i}$ nonzero there. The form on the other $n-1$ arguments after
fixing this coefficient is a nonzero product of linear forms.
Restrict the first and last arrows of the return path to start
and end at the two prescribed vertices. This leaves the named entry
of $A_{j,i}$ times the sum of the monomials of all return paths.
The support of a nonzero product of linear forms is Cartesian.
Two distinct paths would differ at an interior vertex, and combining
their two halves there would give a nonpath in that Cartesian support.
This is impossible.

Fix a vertex $x$ and let $B$ be its $k$ successors. The $k$
cycles through $x$ have distinct vertices in the part at distance
two. Otherwise a path to the same vertex could be completed by the
same return path in two ways, violating uniqueness for a return
arrow. Each of these $k$ vertices has only one incoming arrow from
$B$. The whole second neighborhood has $c_2=2k-1$ vertices.
The $k^2-k$ remaining arrows from $B$ must therefore fill the other
$k-1$ vertices to their full indegree $k$. In particular two distinct
members of $B$ have exactly $k-1$ common successors.

If $k\ge3$, two successor sets $B,B'$ in the same part that meet
have a common member with just $k$ outgoing arrows. Its two sets of
$k-1$ shared successors must intersect. A vertex of this intersection
has full predecessor set both $B$ and $B'$, so $B=B'$.
Thus any two successor sets are equal or disjoint, in every part.
This contradicts the intersection size $k-1$ just obtained.
It follows that $k=2$ and $d=n$.

\subsection{The case of two neighbors}
For completeness, the coordinate pattern is determined in this case.
Two vertices in a part that share a predecessor have exactly one
common successor. Applying the reverse assertion gives the converse
and excludes repeated pairs. Joining vertices with a shared
predecessor therefore gives a simple $2$-regular graph on each part.
The vertices in the next part correspond to its edges, with two
of them adjacent precisely when the edges meet. The components
propagate from part to part. Since each vertex reaches all $d$
vertices at distance $n-1$, there is only one component.

Label the first part cyclically by $\mathbb Z/n\mathbb Z$ and
successive parts so the arrows are $i\to i$ and $i\to i+1$.
After one turn the resulting labels of the first part may differ
from the original labels by a permutation. From each starting vertex,
a nonzero displacement $s$ modulo $n$, $1\le s<n$, would give
$\binom ns>2$ return paths. There are exactly two, so the permutation
is the identity. Conversely, in this pattern a closed path has all
increments zero or all increments one. Its $2n$ paths give a
restriction to $\Delta_{n,2n}$ over every field.

In particular equality in \eqref{eq:equal} holds precisely when
each $d_\ell$ belongs to $\{1,n\}$. For $d=n$ even the individual
rank-one substitutions are scaled matrix units in the chosen bases, since
the row neighborhoods are distinct. The row groups are therefore
singletons, and the same argument identifies each row covector
with a basis covector.

\section{The stable value for associative algebras}\label{sec:algebra}

Let $A$ be a nonzero finite-dimensional unital associative algebra
over $K$. Write $P_k(A)$ for the tensor of $k$-fold multiplication,
of order $k+1$. The associated form is
\[
   (x_1,\ldots,x_k,\varphi)\longmapsto\varphi(x_k\cdots x_1),
                  \qquad \varphi\in A^* .
\]
Write $q_k(A)=\Q(P_k(A))$ and include $q_1(A)=\dim_K A$.
As explained in Section~\ref{sec:intro}, these integers are
nonincreasing in $k$.

Let $R$ be the Jacobson radical and let $l\ge1$ be least with
$R^l=0$. By the structure theory of finite-dimensional algebras
\cite{Pierce} we can write
\begin{equation}\label{eq:wedderburn}
 S=A/R\simeq\prod_{\alpha=1}^m\Mat_{d_\alpha}(D_\alpha),\qquad
 s=\sum_\alpha d_\alpha,\qquad N=\dim_K S ,
\end{equation}
where $D_\alpha$ are finite-dimensional division algebras over $K$.
The sizes in $s$ are measured over the respective division algebras.

\begin{theorem}\label{thm:algebra}
For every field $K$ the eventual value of $q_k(A)$ is $s$. More
precisely,
\begin{align}
  s\le q_k(S)&\le s+\frac{N-s}{k},\label{eq:semi}\\
  q_k(A)&=s\quad\text{if}\quad
 k\ge(N-s+1)\big((l-1)(s+1)+1\big).\label{eq:stabilize}
\end{align}
\end{theorem}

\subsection{The semisimple case}
The multiplication tensor of a quotient algebra is a restriction
of that of the algebra. Use a $K$-linear section for each input
and the quotient map on the output. Diagonal matrices with entries in $K$ give the lower
bound $s$.

For the upper bound in \eqref{eq:semi} suppose $k\ge2$. The prefix
spaces of a restriction of $P_k(S)$ lie in $S$ itself. For $1\le t\le k$
the complementary constant inputs followed by the corresponding
output functional give maps $\lambda_t:W_t\to K^r$ as in
Section~\ref{sec:cycle}. The transition maps are left multiplications.
In the flag argument take right $D_\alpha$-subspaces of
$D_\alpha^{d_\alpha}$ as range subspaces. The dimensions in $|H|$
and in $\omega(H)$ are now measured over the respective $D_\alpha$,
while $f_X(H)$ is measured over $K$.
The proof uses only the subspace dimension formula, a basis adapted
to two flags in each block, and the endpoint bound, which becomes
\[
             f_X(H)\le
       \sum_\alpha d_\alpha(\dim_K D_\alpha)\dim_{D_\alpha} H_\alpha.
\]
The dimension formula and the basis construction hold over division
algebras as well. All maps of range spaces are right linear.
In the proof of Theorem~\ref{thm:chain} we therefore take $n=k+1$ and
\[
        L_\alpha=\frac{d_\alpha\dim_K D_\alpha+k-1}{k}.
\]
All $S_t$ equal $\sum_\alpha d_\alpha L_\alpha=s+(N-s)/k$,
proving \eqref{eq:semi}. For $k=1$ it is immediate.

\subsection{A comparison on disjoint intervals}
The following assertion uses any nilpotent two-sided ideal.
It does not require a splitting as algebras.

\begin{lemma}\label{lem:intervals}
Let $I^l=0$, let $r\le q_k(A)$ and let $B_1,\ldots,B_h$ be
pairwise disjoint nonempty intervals of $\{1,\ldots,k\}$. Then
\begin{equation}\label{eq:intervals}
      \sum_{j=1}^h \bigl(r-q_{|B_j|}(A/I)\bigr)_+\le (l-1)r .
\end{equation}
\end{lemma}

\begin{proof}
Fix an exact restriction of size $r$ and use the prefix spaces
$W_t\subseteq A$ with label maps $\lambda_t$. Write $X_{t,i}$ for
the coefficient at input $t$ and label $i$. Thus
\[
   \lambda_{t+1}(X_{t+1,i}Y)=(\lambda_t(Y))_i e_i
                    \qquad(Y\in W_t).
\]
Take $W_0=K1$ and $\lambda_0(1)=(1,\ldots,1)$. With $I^0=A$ put
\[
        h_i(t)=\max\{a:\text{some }Y\in W_t\cap I^a
                                \text{ has }(\lambda_t(Y))_i\ne0\}.
\]
Each $h_i$ starts at zero, is nondecreasing by the transition rule,
and is at most $l-1$.

Fix an interval $\{a+1,\ldots,b\}$. Let $F$ be the set of labels
with $h_i(a)=h_i(b)$. We show that $q_{b-a}(A/I)\ge |F|$.
Let $Z$ be the span of all products on the interval. For $i\in F$
choose $Y_i\in W_a\cap I^{h_i(a)}$ with $(\lambda_a(Y_i))_i=1$.
On $Z$ consider the functional
\[
                          X\longmapsto(\lambda_b(XY_i))_i.
\]
It vanishes on $Z\cap I$ since then $XY_i$ belongs to
$W_b\cap I^{h_i(b)+1}$. It therefore descends to the image of $Z$
in $A/I$ and extends linearly to all of $A/I$.
On an interval word its value is one for the constant word of
label $i$ and zero otherwise. Project the interval inputs to
$A/I$ and use just the labels in $F$. The descended functionals
read out the claimed diagonal.

Thus the positive deficit on the interval is at most the number
of labels whose height increased there. Each label can increase
on at most $l-1$ disjoint intervals.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:algebra}]
Set $b=N-s+1$. Inequality \eqref{eq:semi} gives $q_b(S)=s$.
If $q_k(A)\ge s+1$, apply Lemma~\ref{lem:intervals} with $I=R$,
$r=s+1$ and $\lfloor k/b\rfloor$ disjoint intervals of length $b$.
This gives $\lfloor k/b\rfloor\le(l-1)(s+1)$, proving
\eqref{eq:stabilize}.
\end{proof}

\subsection{Sharpness when the quotient is a product of copies of the field}
For $S=K^s$, the interval bound determines the entire worst-case
profile as the radical varies.

\begin{theorem}\label{thm:paths}
Fix $s,l\ge1$. For $k\ge l$, among all finite-dimensional unital
$K$-algebras with $A/R\simeq K^s$ and radical of nilpotency index
$l$, the largest value of $q_k(A)$ is
\begin{equation}\label{eq:paths}
                         \left\lfloor\frac{ks}{k-l+1}\right\rfloor .
\end{equation}
For $1\le k<l$ the values are unbounded. In particular the
threshold $(l-1)(s+1)+1$ in this case is optimal.
\end{theorem}

\begin{proof}
Apply \eqref{eq:intervals} to the $k$ singleton intervals.
Since $q_1(K^s)=s$, we obtain $k(r-s)\le(l-1)r$.

Conversely, take any $r\ge s$ satisfying this last inequality.
For each input $t$, declare $r-s$ labels inactive and $s$ active.
Choose the inactive labels by reading consecutive batches of $r-s$
terms from the repeated list $1,\ldots,r,1,\ldots,r,\ldots$.
Each label is inactive at most $\lceil k(r-s)/r\rceil\le l-1$ times.
At each time assign the active labels bijectively to $s$ vertices.
Keep the assignment of labels active at two consecutive times,
and then complete the next bijection arbitrarily.

For each label $i$ choose vertices $v_{0,i},\ldots,v_{k,i}$.
Whenever $i$ is active at $t$, prescribe both $v_{t-1,i}$ and
$v_{t,i}$ to be its assigned vertex. These prescriptions agree
where they overlap. Fill the remaining entries arbitrarily.
Whenever $i$ is inactive at $t$, introduce a distinct arrow
from $v_{t-1,i}$ to $v_{t,i}$ marked by $(t,i)$.

Use the path algebra of this finite directed multigraph, adding a
loop if necessary, modulo all paths of length at least $l$.
The ideal of positive-length paths is nilpotent of index $l$ and
the quotient is $K^s$, so this ideal is exactly the radical.
Use the convention that the rightmost path is traversed first.
At input $t$ label $i$ is encoded by its vertex idempotent when
active and by its marked arrow when inactive. Each constant word
gives a nonzero path. To give this same path, another word must
use exactly the same marked arrows at their prescribed times.
At every remaining time the path forces the vertex, and just one
active label is assigned to it. The argument also applies to a path
of length zero, with its vertex specified. Hence the $r$ coordinate
functionals of these paths give an exact restriction. For $k<l$
the construction permits arbitrarily large $r$. For $k\ge l$ take
the value in \eqref{eq:paths}.
\end{proof}

\begin{example}\label{ex:field}
For a simple extension $E/K$ of degree $h$ with
$|K|\ge 1+\lfloor(h-1)/k\rfloor$, \eqref{eq:semi} is sharp after
rounding down. Namely,
\[
                q_k(E)=1+\left\lfloor\frac{h-1}{k}\right\rfloor .
\]
Indeed $s=1$. For the reverse inequality, use polynomial interpolation
as in \cite[Section~3]{CY}. Write $E=K[\theta]$ and put
$m=1+\lfloor(h-1)/k\rfloor$. Encode each input by evaluating at
$\theta$ its interpolant of degree at most $m-1$ at $m$ fixed distinct
points of $K$. The product of the $k$ interpolants has degree at
most $k(m-1)<h$. It can therefore be read linearly from the power
basis and evaluated at the original points.
\end{example}

\section{Stabilization under degeneration}\label{sec:permutations}

In this section $K=\C$ and $\underline q_k(A)=\bQ(P_k(A))$.
We prove the same stable value for border subrank by a different
argument. The price is a larger bound on the order.
For $r\ge2$ put
\[
    M_r=r!,\qquad
    b_r=\left\lfloor
       \frac{\log(M_r-1)}{\log(M_r/(M_r-1))}
                           \right\rfloor+1 .
\]
Equivalently $b_r$ is the first positive integer $b$ with
$M_r^b>(M_r-1)^{b+1}$.

\begin{theorem}\label{thm:borderstable}
Let the semisimple quotient of $A$ have matrix sizes
$d_1,\ldots,d_m$ with $s=\sum_i d_i$, and let $R^l=0$.
Then
\begin{equation}\label{eq:borderstable}
           \underline q_k(A)=s\qquad
           \text{for }k\ge b_{s+1}\big((s+1)(l-1)+1\big).
\end{equation}
For $A/R\simeq\C^s$ the extremal values and threshold
in Theorem~\ref{thm:paths} hold unchanged for border subrank.
\end{theorem}

\subsection{Permutation identities}
For a form $T$ of order $k+1$ use $r$ variables $x_{j,1},\ldots,x_{j,r}$
in each argument $j$ and denote the variables in the last argument
by $z_1,\ldots,z_r$. For a tuple of permutations
$\sigma=(\sigma_1,\ldots,\sigma_k)\in\mathfrak S_r^k$ define
\begin{equation}\label{eq:poly}
    F_\sigma(T)=\prod_{a=1}^r
            T(x_{1,\sigma_1(a)},\ldots,x_{k,\sigma_k(a)},z_a).
\end{equation}
These are multilinear forms in $(k+1)r$ independent arguments.
A linear dependence among them persists under restriction and
coefficientwise limits, since it is a polynomial identity.
For $\Delta_{k+1,r}$ they are independent. Set $z_a=e_a$ and
$x_{j,\sigma_j(a)}=e_a$ to isolate $\sigma$.
Thus
\begin{equation}\label{eq:independence}
           \bQ(T)\ge r\quad\Longrightarrow\quad
           \dim\Span\{F_\sigma(T)\}=M_r^k .
\end{equation}

For $T=P_k(A)$ the same test can be expressed inside $A^{\otimes r}$.
Set $X_j=\bigotimes_{a=1}^r x_{j,a}$. Write $X_j^\pi$ for the
tensor with factors taken in the order $\pi(1),\ldots,\pi(r)$.
Then $F_\sigma(T)$ is obtained by pairing
\begin{equation}\label{eq:replicas}
                  X_k^{\sigma_k}\cdots X_1^{\sigma_1}
\end{equation}
with $\bigotimes_a z_a$. The products are in the tensor product
algebra. Since pure tensors of functionals span the dual, the linear
relations for \eqref{eq:poly} and \eqref{eq:replicas} coincide.

\begin{lemma}\label{lem:permutation}
Suppose an algebra $S$ embeds in $\Mat_s(\C)$ and $r>s$. For $b$
inputs from $S$, the span of the multilinear maps
\eqref{eq:replicas} has dimension at most $(M_r-1)^{b+1}$.
\end{lemma}
\begin{proof}
Realize $S^{\otimes r}$ on $(\C^s)^{\otimes r}$. Writing $U_\pi$
for the permutation operator on this tensor power,
$X_j^\pi=U_\pi^{-1}X_jU_\pi$ in the usual left action convention.
There are $b+1$ permutation operators in the expanded product,
counting the two ends and combining adjacent operators. Their
linear span in any position has dimension at most $M_r-1$,
since $\sum_\pi\operatorname{sgn}(\pi)U_\pi=0$ by $r>s$.
The product is multilinear in these $b+1$ operators.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:borderstable}]
Let $\mathcal I=\ker(A^{\otimes r}\to(A/R)^{\otimes r})$.
It is the sum of the $r$ ideals with $R$ in one position and $A$
in the others. In particular,
\[
                        \mathcal I^{r(l-1)+1}=0.
\]
Use $r=s+1$ and embed $A/R$ by its block diagonal representation.
On a block of $b_r$ consecutive inputs Lemma~\ref{lem:permutation}
gives a nonzero coefficient array for which the linear combination
of \eqref{eq:replicas} vanishes modulo $\mathcal I$.
Take $r(l-1)+1$ disjoint consecutive blocks of this length and
multiply the combinations in order, with fixed permutations on
any remaining inputs. All products vanish in $A^{\otimes r}$.
The resulting coefficient array is nonzero, since it is the tensor
product of nonzero arrays. This contradicts \eqref{eq:independence}
if $\underline q_k(A)\ge s+1$. The diagonal in the quotient gives
the matching lower bound.

Now suppose $A/R=\C^s$ and take any $r>s$. At a single input take
the alternating sum $\sum_{\pi}\operatorname{sgn}(\pi)X_j^\pi$.
It belongs to $\mathcal I^{r-s}$. Indeed, split $A$ as a vector
space into $R$ and an $s$-dimensional complement, and expand
multilinearly. Each term with more than $s$ inputs from the
complement vanishes upon alternation, and every other term has
at least $r-s$ radical factors. The product of the $k$ alternating
sums gives a relation if $k(r-s)>r(l-1)$. Therefore
\eqref{eq:paths} is an upper bound for $\underline q_k(A)$ when
$k\ge l$. The exact constructions in Theorem~\ref{thm:paths}
give sharpness, including unboundedness for $k<l$.
\end{proof}

\subsection{A degree obstruction for periodic matrix product states}
The factorial scale in this proof is intrinsic to equations of
degree $d+1$. For any given finite local dimensions, let
$\mathcal V_{n,d}$ be the closure of the set of all restrictions
of $C_n(d)$ to those dimensions. These are periodic matrix product
states of bond dimension at most $d$, allowing arbitrary tensors
at the different sites.

\begin{theorem}\label{thm:degree}
For all $n\ge3$ there is no nonzero polynomial of degree at most
$d$ vanishing on $\mathcal V_{n,d}$. Put $M=(d+1)!$.
\begin{enumerate}
\item If $n<M$, there is no such polynomial of degree $d+1$ either.
\item If $M^{n-1}>(M-1)^n$, there is a homogeneous equation of
degree $d+1$ for local dimensions $d+1$ which is nonzero on
$\Delta_{n,d+1}$.
\end{enumerate}
\end{theorem}
\begin{proof}
We first explain why the test \eqref{eq:poly} detects equations.
The set is a cone, so it suffices to consider a homogeneous equation
of degree $r$. Evaluating each tensor coordinate on a restriction
substitutes $C_n(d)$ at one chosen column of each local map.
Separate the polynomial into multidegrees in these columns by
scaling them independently. Take a nonzero component.
Polarize every column of multiplicity $b$ into $b$ independent
columns by taking the coefficient of the product of their scalar
parameters. This gives a linear combination of \eqref{eq:poly},
with the copies ordered by the last argument.
Its formal coefficients are not all zero. Identifying copies of
each column again recovers the original component multiplied by
the product of the factorials of its multiplicities.
Conversely any dependence in \eqref{eq:poly} gives an equation
by taking the variables to be the columns of the local maps.
A suitable permutation of the columns makes the resulting equation
nonzero on the diagonal.

For the cycle put $G=\mathfrak S_r$. In the $r$ copies of the
trace, the matching across a cut is a permutation recording how
the copies on one side are paired with those on the other.
Once the order of the copies at the last site is fixed, the
$n$ consecutive matchings run bijectively through
\[
             \Omega=\{(\pi_1,\ldots,\pi_n)\in G^n:
                                      \pi_1\cdots\pi_n=1\}.
\]
Indeed the local orders are recovered by successive composition
starting at the fixed site. Orient the matchings consistently
around the cycle, reversing the list if needed for composition.
Regroup the matrix-entry indices of the multilinear form
\eqref{eq:poly} by cuts. Its coefficient array is then the tensor
product of the $n$ permutation matrices $U_{\pi_i}$ acting on
$(\C^d)^{\otimes r}$. This follows directly by writing the
Kronecker delta for the equality of the two matched indices at
each cut. For $r\le d$ these matrices are independent, by applying
them to a word with distinct indices.

For $r=d+1$ their only relation is the alternating sum. To see
this, apply any relation to a word with just one repeated index,
in the two positions of an arbitrary transposition $\tau$. The
coefficient at $\pi$ must be the negative of that at $\pi\tau$.
Since transpositions generate $G$, the assertion follows.

Multiplying $U_\pi$ by $\operatorname{sgn}(\pi)$ changes the
relation to the all-ones vector. Thus linear independence on
$\Omega$ is equivalent to injectivity on functions supported
there of the orthogonal projection
\[
                          \prod_{i=1}^n(1-D_i),
\]
where $D_i$ averages in the $i$th coordinate of $\C^{G^n}$.
A nonzero function $f$ supported on $\Omega$ satisfies
$\|D_i f\|^2=\|f\|^2/M$, since each coordinate line meets
$\Omega$ exactly once. If the product of projections kills $f$,
then $\sum_i\|D_i f\|^2\ge\|f\|^2$ by simultaneous diagonalization.
This requires $n\ge M$, proving the first assertion.
For the second, the dimension of the projected space is $(M-1)^n$
and $|\Omega|=M^{n-1}$. The dependence gives the claimed equation.
\end{proof}

Theorem~\ref{thm:degree} concerns the degree of equations,
independently of the true stabilization time. For example,
$\bQ(C_4(2))=2$ by \cite[Example~4.7]{CGZ}, even though
degree three gives no equation at order four. The proof of that
example uses the degree-six hypersurface of
\cite[Theorem~5.3]{BDG} for four local dimensions equal to two.

\section{Integer thresholds and stabilization}\label{sec:discrete}

The bound \eqref{eq:equal} can be strengthened for equal-size
summands by charging only integer levels of the filtration. Define
\[
 \psi_b(r)=\sum_{j\ge1}(r-jb)_+,\qquad x_+=\max\{x,0\}.
\]
This is the least number of unordered pairs in a common class
when $r$ labels are partitioned into at most $b$ classes. Indeed,
the minimum occurs when class sizes differ by at most one.

\begin{theorem}\label{thm:discrete}
If $r=\Q(C_n(d)^{\oplus J})$ and $b=Jd$, then
\begin{equation}\label{eq:discrete}
                  2(n-1)\psi_b(r)\le(d-1)r.
\end{equation}
In particular, $\Q(C_n(d))=d$ for $n>(d^2+1)/2$.
\end{theorem}

\begin{proof}
Use the same product spaces as in Section~\ref{sec:cycle}.
In this section only, use unshifted flags, maximizing
$f_X(H)-p|H|$. Their parameters are in $[0,d]$.
Write $H_t(j+)$ for the member of the $W_t$ flag immediately
after the integer $j$, and $G_t(j)$ for the greatest maximizer at
$j$ for $U_t$. The two flags are split by one basis in each block
as before. Denote the jump parameters in this normalization by
$h_v,g_v$, and put $b_v=h_v-g_v$, so that $\sum_v b_v=r$.

For an integer $1\le j<d$, every transition $A$ satisfies
\begin{equation}\label{eq:integer-transfer}
                  A H_t(j+)\subseteq G_{t+1}(j).
\end{equation}
Indeed, repeat the proof of Lemma~\ref{lem:transfer} with
$H=H_t(j+)$ and $G=G_{t+1}(j)$. If the dimension gained in the
range modulo $G$ is $q=|G+AH|-|G|>0$, the first dimension estimate
is now \emph{strictly} greater than $jq$. Since it is integral,
it is at least $jq+1$. Losing one dimension still contradicts
greatest maximality at $j$.

At each time $t$ the area inequalities imply
\begin{align*}
 \sum_{j=1}^{d-1}\bigl(m_t(H_t(j+))-m_t(G_t(j))\bigr)
   &\ge \sum_v b_v\bigl(\lceil h_v\rceil-1-\lfloor g_v\rfloor\bigr)\\
   &\ge \sum_v b_v(\lceil b_v\rceil-1)\\
   &\ge 2\psi_b(r).
\end{align*}
In the first line $g_v=d$ can occur only if $b_v=0$.
For the last inequality, the convex function
$F(x)=2\sum_{k\ge1}(x-k)_+$ on $[0,\infty)$ satisfies
$F(x)\le x(\lceil x\rceil-1)$ by comparison on each unit
interval. Apply Jensen's inequality to the $b=Jd$ numbers $b_v$.

For fixed $j$ the sum of the differences over $t$ is at most $r$,
by \eqref{eq:integer-transfer} and the quotient isomorphism.
This telescoping uses only
$m_t(H_t(j+))\le m_{t+1}(G_{t+1}(j))$ and the two endpoint
bounds, regardless of the signs of individual differences.
Summing over $j$ proves \eqref{eq:discrete}. A restriction of
size greater than $d$ would give one of size $d+1$, for which
$\psi_d(d+1)=1$.
\end{proof}

\begin{corollary}\label{cor:odd}
For $d\ge2$ one has $\Q(C_n(d))=d$ already at
$n=\lceil(d^2+1)/2\rceil$.
\end{corollary}

\begin{proof}
Only odd $d\ge3$ needs consideration. If $r=d+1$ is attained,
there is equality in \eqref{eq:discrete} with $J=1$. Apply the
proof with any site as the first one. Then $U_1=0$, so that
$g_v=0$ and $b_v=h_v$ at $t=1$. Equality in the last two estimates
of the proof implies that the $d$ numbers $h_v$ consist of one
$2$ and $d-1$ copies of $1$. Indeed, equality in Jensen's
inequality at mean $1+1/d$ forces all of them into $[1,2]$,
and $F(x)<x(\lceil x\rceil-1)$ in the interior of this interval.

Thus $H_1(1+)$ is a line and $W_1[H_1(1+)]$ has dimension two.
Its label image is a coordinate plane. To see this, equality in
the telescoping bound implies that the next space
$\lambda_2(W_2[G_2(1)])$ also has dimension two. It contains all
coordinate projections of the first image by
\eqref{eq:integer-transfer}. Since the first substitution is
injective, two of its coefficient matrices have the same image
line. We obtain one such pair of labels at each site.

These pairs form a simple triangle-free graph on the $d+1$ labels.
Indeed, a pair of rank-one matrices with the same image permits
a change between the two labels immediately after that site.
A repeated pair would permit a closed sequence of two changes,
and a triangle a closed sequence of three, in cyclic order.
To see that the corresponding trace is nonzero, cut the product
at the shared lines. On each segment use the constant label between
the changes. Its map from one line to the next is nonzero,
since the trace for this constant label is one. The closed
product has image in the starting line and acts on it by a
nonzero scalar. This contradicts diagonality.
By Mantel's bound, proved below, there can be at most
$\lfloor(d+1)^2/4\rfloor$ pairs. This is smaller than $(d^2+1)/2$.
\end{proof}

\section{Coordinate restrictions on long cycles}\label{sec:coord}

Write $\Q_{\rm mon}$ for subrank under monomial restrictions in
the given matrix-unit bases. A local map can delete basis entries,
rescale them and relabel them injectively. Equivalently, the surviving
terms must be diagonal after relabelling.
The full linear result \eqref{eq:equal} gives an upper bound for
$\Q_{\rm mon}$ as well. In the range $n\ge d$ we can determine the
latter quantity exactly.

\begin{theorem}\label{thm:coordinate}
Let $n\ge3$ and $n\ge d$. Then
\begin{equation}\label{eq:mon}
       \Q_{\rm mon}(C_n(d))
            =\left\lfloor 2n-2\sqrt{n(n-d)}\right\rfloor .
\end{equation}
More generally, for $d<r\le2d$ a monomial restriction of size $r$
exists if and only if
\begin{equation}\label{eq:mantel}
                     n(r-d)\le \left\lfloor r^2/4\right\rfloor .
\end{equation}
\end{theorem}

\begin{proof}
Represent the $r$ surviving words by $r$ labels. At each cut,
partition the labels according to the index used there. There are
at most $d$ classes. A cyclic sequence of local labels survives
precisely when the two labels across every cut are in the same
class at that cut. In particular a change of label is possible
at a cut whenever two labels share a class there. A nonconstant
closed sequence of such changes is forbidden. Two labels cannot
share a class at two cuts, since changing at those two cuts would
return to the original label.

At every cut draw a tree on each class, including the isolated
vertices. This contributes at least $r-d$ edges and no edge is
repeated. The union is triangle-free. Indeed, two edges of a
triangle drawn at the same cut would place all three labels in
one class, precluding the third edge at any other cut. One cut
alone gives a forest. For a triangle with three distinct cuts one
can traverse its edges in the cyclic order of those cuts, yielding
a forbidden sequence. Thus \eqref{eq:mantel} follows from Mantel's
theorem. Equivalently, for $e$ edges and degrees $a_i$, summing the
bound $a_i+a_j\le r$ over edges gives
$4e^2/r\le \sum_i a_i^2\le er$.

For the converse put $s=r-d$, $p=\lfloor r/2\rfloor$ and $q=r-p$,
so that $1\le s\le p\le q$. Take two disjoint sets of labels
$L_0,\ldots,L_{p-1}$ and $R_0,\ldots,R_{q-1}$.
List the $pq$ edges of the complete bipartite graph in the order
\begin{equation}\label{eq:shifts}
      (L_i,R_{i+t\bmod q})\qquad
      (t=0,\ldots,q-1,\quad i=0,\ldots,p-1),
\end{equation}
with $t$ the outer index. Use the first $ns$ edges, which exist by
\eqref{eq:mantel}, and split them into consecutive batches of $s$.

Each batch is a matching. If $s=p$ this follows from alignment
with the shifts. If $s<p$, a batch crossing a shift boundary uses
$a$ final left indices $p-a,\ldots,p-1$ from one shift and
$s-a$ initial indices $0,\ldots,s-a-1$ from the next.
After subtracting the first shift modulo $q$, the corresponding
right indices are $p-a,\ldots,p-1$ and $1,\ldots,s-a$.
These are disjoint since $s<p$.

At each cut identify the matched pairs and keep all other labels
separate. This gives exactly $d$ classes at that cut. Assign a distinct
matrix index to each class. At a site the ordered pair of adjacent
indices determines the label, since no edge is repeated. Keep exactly
the entries indexed by these pairs, using the label as the output
coordinate.

If a nonconstant term survives, its changes form a closed walk in the
bipartite graph. Start with the first change in the linear order of
the cuts. Since the shifts are nondecreasing and each shift forms
a matching, consecutive changes have strictly increasing shifts.
Write them as $t_1<\cdots<t_{2h}$. If the walk starts on the left,
its net change of index modulo $q$ is
$-\sum_{i=1}^h(t_{2i}-t_{2i-1})$. Starting on the right reverses
the sign. The sum is positive and at most $q-1$, a contradiction.
This proves sufficiency.

When $n\ge d$, \eqref{eq:equal} gives $\Q(C_n(d))\le2d$.
Solving \eqref{eq:mantel} in $d<r\le2d$ and including the $d$
diagonal entries proves \eqref{eq:mon}.
\end{proof}

\begin{corollary}\label{cor:threshold}
For a fixed width $d\ge3$, let $n_*(d)$ be the largest order $n\ge3$
with $\Q(C_n(d))>d$. Then
\[
           \left\lfloor\frac{(d+1)^2}{4}\right\rfloor
              \le n_*(d)\le\left\lfloor d^2/2\right\rfloor.
\]
In the monomial case the left endpoint is exact.
\end{corollary}
\begin{proof}
Use $r=d+1$ in \eqref{eq:mantel} for the lower bound. The upper
bound follows from Corollary~\ref{cor:odd} and monotonicity of
the subrank of iterated multiplication.
\end{proof}

For $n\ge d$ the smaller root in \eqref{eq:mon} exceeds $d$ by
$d^2/\big(n(1+\sqrt{1-d/n})^2\big)$. Thus for
$d\le n=o(d^2)$ and $d\to\infty$ even the unrestricted excess
$\Q(C_n(d))-d$ has order $d^2/n$.

\subsection{The last order for a coordinate degeneration}

We next allow the retained entries to be multiplied by arbitrary
integer powers of a parameter $\eps$ before passing to the limit.
We still use the matrix-unit bases and injective relabellings.
Write $\bQ_{\rm mon}$ for the resulting quantity over $\C$.
The two coordinate thresholds differ by a factor tending to two.

\begin{theorem}\label{thm:mon-border}
For $d\ge2$ and $n\ge3$,
\[
       \bQ_{\rm mon}(C_n(d))>d
                  \quad\Longleftrightarrow\quad
                       n\le\binom{d+1}{2}.
\]
\end{theorem}

\begin{proof}
It suffices to test $d+1$ labels. Each cut must identify at least
one pair. No pair can coincide at two cuts. Otherwise the two words
obtained by interchanging the labels on the arc between those cuts
use the same local entries in total as the original two. Their total
weight is zero, whereas both words must have strictly positive weight.
This proves necessity.

For sufficiency label the words by $\{1,\ldots,d+1\}$. List all
unordered pairs in order of increasing sum of their endpoints, breaking
ties arbitrarily, and use the first $n$ pairs. At each cut identify
just its designated pair and use distinct indices for the other
labels. As before, the two indices at a site determine its label.

We construct local weights that charge a change from $a$ to $b>a$
the amount $bB^{d+1-a}$, and the reverse change its negative,
where $B>2n(d+1)$. On a cut with pair $a<b$, assign potential
$bB^{d+1-a}$ to $b$ and zero to all other labels.
At each site use the potential of its label on the incoming cut
minus its potential on the outgoing cut. The total over a word
is the sum of the specified charges at the changes of label.
Constant words have weight zero.

Suppose a word changes labels. Starting at the first change in the
linear list, record its successive labels as
$x_0,x_1,\ldots,x_m=x_0$. Two consecutive changes involve a common
label and hence cannot have equal endpoint sums. Thus
$x_{i-1}<x_{i+1}$ for $1\le i<m$. Even $m$ is impossible.
For odd $m$ the least visited label is $x_1$, occurring only once,
since
\[
         x_1<x_3<\cdots<x_m=x_0<x_2<\cdots<x_{m-1}.
\]
The two charges incident to this least label contribute
$(x_2-x_0)B^{d+1-x_1}$. All other charges together have smaller
absolute value. Thus every nonconstant word has positive weight,
as required.
\end{proof}

\section{Border subrank and tensor powers}\label{sec:border}

For the comparisons with limits we work over $\C$.
The following lower bound is the degeneration of
\cite[Theorem~4.1 and Proposition~4.6]{CGZ}, in a choice of signs
that makes the count transparent. The four-site case is
\cite[Section~5.2]{CLVW}.

\begin{lemma}\label{lem:border}
For $n\ge4$ and $m=n-2$,
\begin{equation}\label{eq:border}
    \bQ(C_n(d))\ge
     B_n(d):=d+2\sum_{i=1}^{d-1}\left\lfloor\frac{i}{m}\right\rfloor
     =\frac{d^2+a(m-a)}{m},\qquad a=d\bmod m.
\end{equation}
\end{lemma}
\begin{proof}
Index a term of the trace by the successive indices
$x_0,x_1,\ldots,x_m,z$ in $\{0,\ldots,d-1\}$.
Let $p=\lfloor(d-1)/m\rfloor$. Assign it the weight
\[
     \sum_{i=1}^m
       \big(x_{i-1}+x_i-(d-1)+(-1)^{i-1}(z-p)\big)^2 .
\]
The coefficients of $z x_i$ cancel for $1\le i<m$.
The weight is therefore the sum of integer functions of adjacent
pairs. Multiplying each entry by the corresponding power of $\eps$
is a local substitution for $\eps\ne0$. All total weights are
nonnegative, so the limit keeps exactly the zero-weight terms.

The equations require $x_i=x_0+i(z-p)$ for even $i$ and
$x_i=d-1-x_0-i(z-p)$ for odd $i$. Any adjacent pair recovers
$x_0,z$ and hence the entire term. The surviving terms are therefore
a diagonal. For fixed $z$ their number is
$\max\{0,d-m|z-p|\}$. As $m\ge2$, both sides of $p$ contain at
least $p$ available indices. Summing gives $d+2\sum_{j=1}^p(d-mj)$,
which is \eqref{eq:border}.
\end{proof}

\begin{corollary}\label{cor:separation}
Fix $n\ge4$. If $d\ge(n-2)^2-1$ and $(n,d)\ne(4,4)$, then
for every positive integer $J$,
\[
             \Q(C_n(d)^{\oplus J})<
                        \bQ(C_n(d)^{\oplus J}).
\]
For $n=3$ the same strict comparison holds for every $d\ge2$.
For $d\ge2$ and
\[
          \frac{d^2+1}{2}<n\le\binom{d+1}{2}
\]
one has $\Q(C_n(d)^{\oplus J})<J(d+1)\le
\bQ(C_n(d)^{\oplus J})$. For a single copy the latter conclusion
also holds at the integral left endpoint.
\end{corollary}
\begin{proof}
Put $m=n-2$. For $d>m^2$ the upper bound in
\eqref{eq:intro-cycle} is strictly below $Jd^2/m$.
For $d=m^2$ and $d=m^2-1$, direct substitution in
\eqref{eq:border} gives $B_n(d)=d(d+n-2)/(n-1)$.
Equality in \eqref{eq:intro-cycle} is excluded except for $(4,4)$.
When $n=3$, compare $d(d+1)/2$ with $\lceil3d^2/4\rceil$,
using rigidity at $d=2$. The known degenerations can always be
performed on each summand. For the long-cycle assertion apply
\eqref{eq:discrete} to $r=J(d+1)$, noting
$\psi_{Jd}(J(d+1))=J$, and use Theorem~\ref{thm:mon-border}
and Corollary~\ref{cor:odd}.
\end{proof}

\subsection{Two limits}
For fixed $n\ge3$ and $d\ge2$, let $a$ denote the number of tensor
copies, with corresponding factors grouped. The product of cycles
of widths $d,e$ is a cycle of width $de$, since the trace and
matrix multiplication respect Kronecker products.
The distillation theorem of Vrana and Christandl \cite{VC} gives
the maximal exponential rate. The ratio at the same normalization
stays below one, as expressed in the second estimate below.
\begin{equation}\label{eq:rates}
   \lim_{a\to\infty}\Q(C_n(d^a))^{1/a}=d^2,\qquad
   \limsup_{a\to\infty}\sup_{J\ge1}
        \frac{\Q(C_n(d^a)^{\oplus J})}{Jd^{2a}}\le\frac1{n-1}.
\end{equation}
The second statement is immediate from \eqref{eq:intro-cycle}.
Here is a proof of the first for clarity. Fix $b$ and degenerate
$C_n(d^b)$ to a diagonal of size $s_b\ge c_n d^{2b}$, where
$c_n>0$ is independent of $b$, using Lemma~\ref{lem:border}
or the three-site degeneration \cite{Str}. We may use a polynomial
family of restrictions away from zero, with this diagonal as
constant term. If its degree is $h_b$, its $k$th tensor power
can be interpolated at $kh_b+1$ nonzero points. The constant term
is a restriction of the direct sum of that many copies of
$C_n(d^{bk})$, using one interpolation coefficient in one
argument of each copy. Since $C_n(d)$ restricts to $\Delta_{n,2}$,
$\lceil\log_2(kh_b+1)\rceil$ extra tensor copies suffice.
By supermultiplicativity the limiting root exists and is at least
$s_b^{1/b}$. Let $b$ tend to infinity and use the local dimension
bound for the reverse inequality.

In particular, for $L(n,a)=a^{-1}\log_d\Q(C_n(d^a))$ we obtain
\begin{equation}\label{eq:limits}
       \lim_{n\to\infty}\lim_{a\to\infty}L(n,a)=2,\qquad
       \lim_{a\to\infty}\lim_{n\to\infty}L(n,a)=1.
\end{equation}
The second equality follows from stabilization at each fixed width.

\subsection{Variable order}
The two endpoint rates persist in joint limits. Suppose
$n_a\ge3$ and $a^{-1}\log_d n_a\to\theta\in[0,\infty)$.
Then
\begin{equation}\label{eq:joint}
 \begin{split}
 \max\left\{1,\ \sup_{m\ge3}
           \left(2-\frac2m-(m-2)\theta\right)\right\}
 &\le\liminf_{a\to\infty} L(n_a,a)\\
 &\le\limsup_{a\to\infty} L(n_a,a)
       \le\max\{1,2-\theta\},
 \end{split}
\end{equation}
where $m$ ranges over integers. In particular the limit equals
$2$ for subexponential order and $1$ for $\theta\ge1$.

The upper bound follows from \eqref{eq:equal}. For the lower bound
fix $m\ge3$ and suppose $\theta<1/m$, as otherwise this value of
$m$ adds nothing to the trivial bound. We use the sphere argument
of Behrend \cite{Behrend}. Write $D=d^a$, $n=n_a$,
$B=\lfloor D^{1/m}\rfloor$ and $H=\lfloor B/(2n)\rfloor$.
Choose $S\subseteq\{0,\ldots,H-1\}^m$ with constant squared
Euclidean norm and at least $H^m/(1+mH^2)$ elements.
Use $m$-tuples in $\{0,\ldots,B-1\}^m$ as indices at each cut.
For each $x\in\{0,\ldots,\lfloor B/2\rfloor-1\}^m$ and $v\in S$,
keep the cyclic word
\[
                     x,\ x+v,\ \ldots,\ x+(n-1)v .
\]
Each adjacent pair determines $(x,v)$, including the closing pair.
Any surviving cycle has successive increments
$v_1,\ldots,v_{n-1},-(n-1)v_n$ with $v_i\in S$.
As $v_n$ is the average of the others, equal norms imply
$v_1=\cdots=v_n$. All indices are ordinary integer vectors, so
this argument works in every ground characteristic.
There are $\lfloor B/2\rfloor^m|S|$ labels. Taking the normalized
logarithm proves the lower bound.

\section{The four-cycle at small widths}\label{sec:finite}

The general results give $\Q(C_4(3))=4$.
Indeed, the upper bound is five, with equality excluded by
Theorem~\ref{thm:intro-cycle}, and Theorem~\ref{thm:coordinate}
gives four. At width four the step construction gives
$\Q(C_4(4))=8$. This lower bound is also implicit in the binary
four-party construction in \cite{Su}, where the objective concerns
the probability of obtaining a prescribed target.
The unrestricted border subrank at width four is not determined here.

\subsection{A finite obstruction for coordinate degenerations}
\begin{proposition}\label{prop:trade}
In the matrix-unit bases, $\bQ_{\rm mon}(C_4(4))=8$.
\end{proposition}

\begin{proof}
Suppose a coordinate degeneration keeps nine terms, recorded as words
$(s,w,t,v)$ in $\{0,1,2,3\}^4$. For each of the six pairs of positions,
the nine projected pairs are distinct. For adjacent positions this
follows from diagonality. For opposite positions use the two-cut
interchange in the proof of Theorem~\ref{thm:mon-border}.

A second family of nine words using the same multiset of pairs in
each of the four adjacent positions is an obstruction. It has the same
total weight, zero. But it uses at least one term outside the first
family, which must have positive weight, and all its other terms have
nonnegative weight.

Here are the finite enumeration and its verification procedure.
Choose the nine distinct cells $(s,t)$ in a $4\times4$ array. Up to
independent row and column permutations the $\binom{16}{9}=11440$
arrays give 44 representatives. On each representative, in row-major
order, assign values of $w$ distinct within each row and each column.
Permit a new value only as the next unused integer, starting at zero.
There are 4775 such assignments in total. The same lists apply to $v$.
Take unordered pairs of different assignments on the same array
and require distinct $(w,v)$ pairs. The interchange of $w$ and $v$
just reflects the cycle. This leaves 34261 cases.

For each case, take the nine edges of type $(s,w)$ in the order of
the original words. For each edge in turn try the sixteen choices
of $(t,v)$, rejecting a choice if an edge of type $(w,t),(t,v)$ or
$(v,s)$ is absent or has been used before in its position.
Backtrack on failure and skip the original list at depth nine.
In all 34261 cases this returns a second family.
The ancillary file \texttt{anc/four\_trade.py} implements the enumeration,
then separately compares all four sorted pair lists for every returned
family. The option \texttt{--witnesses} emits the pairs of families.
This finite check is used only in the present proposition.
The lower bound follows from the exact construction.
\end{proof}

\subsection{A coordinate restriction at width eight}
At width eight we have $\Q(C_4(8))\le\lfloor80/3\rfloor=26$
by \eqref{eq:equal}. The following twenty words give a lower bound.
\[
\begin{array}{ccccc}
 2473&0040&7035&3003&3266\\
 2231&1565&0674&1111&6707\\
 4313&7426&2547&5601&0716\\
 6172&4254&6360&5450&4522
\end{array}
\]
Keep the twenty entries specified by adjacent indices at each site,
in cyclic order. No adjacent pair repeats in its position.
With the first index fixed successively at $0,\ldots,7$, the numbers
of compatible words are $3,2,3,2,3,2,3,2$. These counts are obtained
by fixing the opposite index as well, multiplying the numbers of
choices for the two remaining indices and summing over the opposite
index. Their sum is twenty, so no additional word survives.

\section{Further questions}\label{sec:questions}
The exact and coordinate thresholds leave a factor of two in the
leading constant of $n_*(d)$. Can noncoordinate substitutions keep
$d+1$ labels beyond order $\lfloor(d+1)^2/4\rfloor$?
The interval argument for algebras is sharp for a split scalar
quotient. For a fixed noncommutative quotient, how large can the
stabilization time be at a given radical nilpotency index?
For full matrix algebras the border threshold lies between
quadratic and factorial scales. Can one give a polynomial upper
bound by allowing equations of higher degree?
Finally, even for a fixed order $n\ge3$, the results here leave
open whether $\Q(C_n(d))=o(d^2)$ as $d$ grows.

\section*{Disclosure on AI Use}
OpenAI Codex developed the mathematical arguments in this paper,
drafted and revised the text, prepared the references, and wrote
and ran the finite checks. The files \texttt{anc/check.py} and
\texttt{anc/four\_trade.py} use the Python standard library.
Only Proposition~\ref{prop:trade} depends on an exhaustive enumeration.
The remaining checks test the flag inequalities on finite examples,
enumerate products in the path construction, and verify numerical
instances and coordinate restrictions.

\end{document}